\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={The Rank of Perturbed Triangular Matrices under a Rowwise l1 Bound},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\av}{\mathop{\rm avg}}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\title{\vspace{-1.1cm}The Rank of Perturbed Triangular Matrices\\under a Rowwise \(\ell_1\) Bound}
\author{Ryan Saklad}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
How much rank can a unit lower triangular matrix lose if each row receives a total absolute perturbation of at most \(\varepsilon\) above the diagonal?
With entries bounded by one below the diagonal and \(0<\varepsilon\le1\), the minimum real rank has order
\(n(1+\log(1/\varepsilon))/(1+\log(1/\varepsilon)+\log n)\).
This order is attainable even with a factorization into unit \(\ell_1\) row functionals and ternary columns. The construction recursively joins two families of columns. Each join introduces a matrix whose absolute row sums have mean one, but whose fractional moments decay exponentially in the number of tensor factors. Pruning rows with large accumulated error gives the required uniform bound. We also determine the order at budgets above one and give consequences for ordered measurements and sequences of linear predictors.
\end{abstract}

\section{An error budget for an entire row}

Suppose we want to read the coordinates of \(x\in\R^n\) in order from a shorter vector \(Qx\). If the first \(i-1\) coordinates are known, a linear functional of \(Qx\) can use arbitrary information about these coordinates. We can subtract their contribution. The difficulty lies in the last \(n-i\) coordinates. Each one may contribute a small error, and all those errors may have the same sign. This leads to a rank problem with an absolute sum constraint.

Let \(n\ge1\) and \(C\ge0\). Write \(R(n,C)\) for the least rank of a real \(n\times n\) matrix \(A\) satisfying
\begin{equation}\label{eq:problem}
 A_{ii}=1,\qquad |A_{ij}|\le1\quad(j<i),\qquad
 U_i(A):=\sum_{j>i}|A_{ij}|\le C .
\end{equation}
Write \(W(n,C)\) for the least \(d\) for which such an \(A\) factors as \(PQ\), where
\begin{equation}\label{eq:norm}
 P\in\R^{n\times d},\qquad \sum_k |P_{ik}|=1,\qquad
 Q\in\{-1,0,1\}^{d\times n}.
\end{equation}
We call the factorization normalized and \(d\) its width. Every entry of a normalized product has magnitude at most one, even when \(C>1\). The identity gives
\(R(n,C)\le W(n,C)\le n\).
Both quantities equal \(n\) for \(C=0\) by triangularity and equal one for \(n=1\).

For example, the first coordinate can share its two measurements with the next two coordinates. Indeed,
\begin{equation}\label{eq:example}
 \begin{pmatrix}1/2&1/2\\1&0\\0&1\end{pmatrix}
 \begin{pmatrix}1&1&0\\1&-1&1\end{pmatrix}
 =
 \begin{pmatrix}1&0&1/2\\1&1&0\\1&-1&1\end{pmatrix}.
\end{equation}
Averaging the measurements cancels \(x_2\) and leaves \(x_1+x_3/2\). The last two rows recover \(x_2,x_3\) once earlier values are supplied. The product has rank two. The question is whether a bounded sum of errors still permits an unbounded saving factor as \(n\) increases.

\begin{theorem}\label{thm:scale}
For \(n\ge2\) and \(0<\varepsilon\le1\), put
\[
 \gamma=1+\log(1/\varepsilon), \qquad
 z=\frac{n\gamma}{\gamma+\log n}.
\]
Then
\[
 \frac{z}{16}\ \le\ R(n,\varepsilon)\ \le\ W(n,\varepsilon)\
 \le\ \min\{n,1201z\}.
\]
All logarithms are natural unless a base is displayed.
\end{theorem}

Thus at fixed positive tolerance one can save a factor of order \(\log n\). At tolerance \(n^{-c}\) for a fixed \(c>0\), a linear number of dimensions is necessary. For larger budgets the correct scale comes from a smaller effective matrix.

\begin{theorem}\label{thm:large}
For \(n\ge1\) and \(C\ge1\), let \(k=\ceil{C}\) and \(m=\ceil{n/k}\). Then
\[
 \frac{m}{16(1+\log m)}
 \ \le\ R(n,C)\ \le\ W(n,C)\
 \le\ \min\left\{n,\frac{3603m}{1+\log m}\right\}.
\]
\end{theorem}

\paragraph{Relation to earlier rank bounds.}
Alon's perturbed identity problem \cite{alon03,alon09} imposes a small entrywise bound on both sides of the diagonal; related work investigates nearly orthogonal vectors and structural properties of low-rank approximations to the identity \cite{bukhcox,malykhin}. A strict two-sided rowwise \(\ell_1\) bound \(\varepsilon<1\) would force full rank immediately by Gershgorin's circle theorem. Indyk, Mahabadi, Oveis Gharan and Rezaei \cite[Lemma~4.3]{indyk} studied a one-sided entrywise bound in the construction of spectral spanners. Milo \cite[Theorem~1.2]{milo} proved a rank bound for perturbed triangular matrices with \(|A_{ij}|\le\varepsilon\) for each \(j>i\), where \(0<\varepsilon<1/2\). That hypothesis allows \(U_i(A)\) to be as large as \((n-i)\varepsilon\). At the endpoint \(\varepsilon=1\), outside that theorem, the entrywise condition even permits the all-ones matrix of rank one.

Milo's determinant argument adapts directly to give a rank lower bound of order \(z\) in Theorem~\ref{thm:scale}, as we show in Section~\ref{sec:lower}. The main challenge is to attain this order with normalized factors throughout the range of budgets. Milo's scaled Gram construction from mutually unbiased bases \cite[Proposition~4.1]{milo} uses \(k\ge2\) blocks of size \(d\) and a scaling ratio \(\rho\ge1\). Each adjacent upper block has entries of magnitude \(1/(\rho\sqrt d)\), contributing \(\sqrt d/\rho\) in each row. The entry cap on the farthest lower block requires \(\rho^{k-1}\le\sqrt d\). Thus even one upper block costs at least one. A more general obstruction is that real eigenvalues force linear rank at constant budget, as we explain in Section~\ref{sec:lower}. Our construction uses different vectors for columns and for row functionals.

The ordered reading problem arises naturally when recovering coordinates sequentially from rounded linear measurements. Section~\ref{sec:readout} treats this measurement problem directly and also interprets the same construction as a sequence of predictions with small total discrepancy on all earlier inputs.

\section{A weighted determinant bound}\label{sec:lower}

Our lower bound uses the determinant and rank method of \cite{indyk,milo}. We give a row expansion in which the total error budget controls the Euclidean norm of an entire correction row. A diagonal shift keeps the estimate positive up to \(\varepsilon=1\).

\begin{lemma}\label{lem:weighted}
Let \(A,B\) be real \(n\times n\) matrices with row Euclidean norms at most \(a,b\), respectively, where \(a,b\ge0\). For \(0\le q\le1\),
\[
 |\det(A+B)|\,q^{\rank A}\le(qa+b)^n.
\]
\end{lemma}
\begin{proof}
Expand by multilinearity in the rows. For each subset \(S\) of row indices take the rows in \(S\) from \(A\) and all others from \(B\). A nonzero determinant requires \(|S|\le\rank A\), so its weight \(q^{\rank A}\) is at most \(q^{|S|}\), with \(0^0=1\). Hadamard's determinant inequality \cite{hadamard} bounds the weighted magnitude by
\((qa)^{|S|}b^{n-|S|}\). Sum over all subsets.
\end{proof}

\begin{proposition}\label{prop:lower}
For \(n\ge1\), \(0<\varepsilon\le1\) and \(A\) satisfying \eqref{eq:problem} with \(C=\varepsilon\),
\[
 n\log\left(\frac{1+\varepsilon}{7\varepsilon/4}\right)
 \le (\rank A)\log\left(\frac{4\sqrt n}{\varepsilon}\right).
\]
\end{proposition}
\begin{proof}
Let \(V\) be the strictly upper triangular part of \(A\). Take \(B=\varepsilon I-V\). The matrix \(A+B\) is triangular with diagonal \(1+\varepsilon\). Every row of \(A\) has Euclidean norm at most \(\sqrt n\), and each row of \(B\) has squared Euclidean norm at most
\(\varepsilon^2+U_i(A)^2\le2\varepsilon^2\).
Use Lemma~\ref{lem:weighted} with \(a=\sqrt n\), \(b=3\varepsilon/2\) and \(q=\varepsilon/(4\sqrt n)\), and take logarithms.
\end{proof}

With \(L=\log(1/\varepsilon)\), the arithmetic--geometric mean inequality gives
\[
 \log\left(\frac{1+\varepsilon}{7\varepsilon/4}\right)
 \ge \log(8/7)+L/2\ge(1+L)/8.
\]
The last step uses \(\log u\le u-1\) at \(u=7/8\). Also
\(\log(4\sqrt n/\varepsilon)\le 2(1+L+\log n)\).
This proves the lower bound in Theorem~\ref{thm:scale}.

\paragraph{An alternative bound from determinant ratios.}
Suppose \(A\) satisfies \eqref{eq:problem} with \(C=\varepsilon\in(0,1]\). We adapt Milo's argument \cite[Section~2, (1)]{milo} by giving every column weight one. Write \(A_{ij}=u_i^\top v_j\) in \(\R^r\), where \(r=\rank A\), and set
\[
 S=\sum_{j=1}^n v_jv_j^\top,\qquad
 \lambda=\varepsilon^2/n,\qquad
 V_i=\lambda S+\sum_{j>i}v_jv_j^\top\quad(0\le i\le n).
\]
The \(v_j\) span \(\R^r\), so each \(V_i\) is positive definite. The row budget in \eqref{eq:problem} gives
\[
 u_i^\top V_i u_i=\lambda\sum_j A_{ij}^2+\sum_{j>i}A_{ij}^2
 \le \lambda n+U_i(A)^2\le 2\varepsilon^2.
\]
Since \(u_i^\top v_i=1\), Cauchy--Schwarz gives \(v_i^\top V_i^{-1}v_i\ge 1/(2\varepsilon^2)\). Multiplying the determinant ratios for \(V_{i-1}=V_i+v_iv_i^\top\) yields
\[
 \left(1+\frac{1}{2\varepsilon^2}\right)^n
 \le\prod_{i=1}^n(1+v_i^\top V_i^{-1}v_i)
 =\frac{\det V_0}{\det V_n}
 =\left(1+\frac{n}{\varepsilon^2}\right)^r.
\]
Taking logarithms gives \(r\) at least a constant times \(z\) in Theorem~\ref{thm:scale}. When \(L=\log(1/\varepsilon)\to\infty\) and \(L=o(\log n)\), the two bases have logarithms \(2L+O(1)\) and \((1+o(1))\log n\), giving \(r\ge(2-o(1))nL/\log n\).

\paragraph{Why leave real spectra?}\label{par:spectra}
If all eigenvalues of \(A\) are real, the trace argument familiar from \cite[Lemma~2.2]{alon09} gives
\[
 n^2=(\tr A)^2\le(\rank A)\tr(A^2),\qquad
 \tr(A^2)=n+2\sum_{i<j}A_{ij}A_{ji}\le n(1+2C).
\]
Indeed the number of nonzero eigenvalues counted with algebraic multiplicity is at most the rank, so Cauchy--Schwarz applies to that list. At fixed \(C\), even a nonsymmetric matrix with real spectrum requires linear rank. This excludes any matrix similar to a real symmetric matrix.

\section{Sharing width along a binary tree}\label{sec:construction}

The example \eqref{eq:example} shares measurements once. To repeat this operation, we need to control the errors that one group of coordinates contributes to another. The following finite bound makes that tradeoff explicit. Define
\[
 \beta(p)=\frac{(1/2)^p+(3/2)^p}{2}.
\]
For \(0<p<1\), strict concavity gives \(\beta(p)<1\), even though \(\beta(1)=1\).

\begin{theorem}\label{thm:width}
Let \(n,m\ge1\) be integers, \(0<p\le1\), \(0<\varepsilon\le1\) and \(0<\delta<1\). If nonnegative integers \(a,b\) satisfy
\[
 \beta(p)^a\le\delta\varepsilon^p/2,\qquad
 \beta(p)^b\le1/2 ,
\]
then
\[
 W(n,\varepsilon)\le
 \min\left\{n,\frac{n}{(1-\delta)m}+2^{m(a+4b)}\right\}.
\]
\end{theorem}

Here \(m\) counts leaves. Before pruning, each leaf pays for one row per unit of width. The parameters \(a,b\) control how much width we spend to keep a fraction at least \(1-\delta\) of those rows.

\subsection{A split with small fractional moments}

For a matrix \(X\), write \(s_i(X)=\sum_j |X_{ij}|\). Tensor products use lexicographic order, with the first coordinate compared first. Absolute row sums multiply under tensor products.

\begin{lemma}\label{lem:split}
Fix \(0<p\le1\). For any integer \(t\ge0\) there are square matrices \(D,F,T\) of size \(2^t\) such that \(DF=I\), \(s_r(D)=1\) for every \(r\), both \(F,T\) are ternary, and \(T\) is unit lower triangular. Moreover, for \(\alpha_r=s_r(DT)\),
\[
  \av_r \alpha_r^p\le\beta(p)^t,
\]
where the average is uniform over the rows.
\end{lemma}
\begin{proof}
Take the \(t\)-fold tensor powers of
\[
 D_0=\frac12\begin{pmatrix}1&1\\-1&1\end{pmatrix},
 \qquad F_0=\begin{pmatrix}1&-1\\1&1\end{pmatrix},
 \qquad T_0=\begin{pmatrix}1&0\\-1&1\end{pmatrix},
\]
respectively, using \((1)\) when \(t=0\). The sign matrices follow the classical tensor construction of Sylvester \cite{sylvester}. Here \(D_0F_0=I\) and
\(D_0T_0=\left(\begin{smallmatrix}0&1/2\\-1&1/2\end{smallmatrix}\right)\).
Each bit multiplies the row sum by \(1/2\) or \(3/2\) on equally many rows. Averaging the \(p\)-th powers gives equality in the asserted bound. The triangularity follows by inspecting the first differing bit.
\end{proof}

\subsection{What to keep at a node}

At every node we maintain a normalized pair \(P,Q\) with row set \(I\), width set \(J\) and \((PQ)_{ii}=1\). Alongside it keep a square normalized pair \(B,H\) on \(J\) with \(BH=I_J\). In this subsection \(I_J\) denotes the identity matrix on \(J\). We track two lists of nonnegative numbers,
\[
 U_i=U_i(PQ)\quad(i\in I),\qquad Z_j=s_j(BQ)\quad(j\in J).
\]
The first list measures the error that is already present. The second determines the cost of using this node as the right child of a larger one. At a leaf we use \(P=Q=B=H=(1)\), hence \(U=0\), \(Z=1\).

\paragraph{Joining two nodes.}\label{par:join}
Use subscripts \(1,2\) for the children and take a split \(D,F,T\) on a set \(E\) as in Lemma~\ref{lem:split}. The new width set is \(E\times J_1\times J_2\). The rows are those of \(E\times I_1\times J_2\) followed by those of \(E\times J_1\times I_2\), each group in lexicographic order. Omitting identity subscripts where their sizes follow from the products, put
\[
\begin{aligned}
 P&=\begin{bmatrix}D\otimes P_1\otimes B_2\\ I\otimes I\otimes P_2\end{bmatrix},
 & B&=D\otimes B_1\otimes B_2,\\
 Q&=\begin{bmatrix}F\otimes Q_1\otimes H_2 & T\otimes I\otimes Q_2\end{bmatrix},
 & H&=F\otimes H_1\otimes H_2 .
\end{aligned}
\]
Normalization and \(BH=I\) follow factor by factor. The ratio of the row count to the width is
\[
 \frac{|E|(|I_1||J_2|+|J_1||I_2|)}{|E||J_1||J_2|}
 =\frac{|I_1|}{|J_1|}+\frac{|I_2|}{|J_2|}.
\]
Writing \(A_i=P_iQ_i\), we obtain
\[
 PQ=\begin{bmatrix}
 I\otimes A_1\otimes I & DT\otimes P_1\otimes B_2Q_2\\
 * & T\otimes I\otimes A_2
 \end{bmatrix}.
\]
The lower left block only enters the entrywise bound, which holds by normalization. The two diagonal blocks have unit diagonal. In the first block, the two identity factors force equality of their indices. In the second block, an upper entry can be nonzero only at equal first indices by lower triangularity of \(T\), and then only at equal middle indices. Thus the inherited upper sums are exactly those of \(A_1,A_2\). The new lists satisfy
\begin{equation}\label{eq:lists}
\begin{aligned}
 U_{\rm left}(r,i,l)&=U_1(i)+\alpha_r Z_2(l),\\
 U_{\rm right}(r,j,k)&=U_2(k),\\
 Z(r,j,l)&=Z_1(j)+\alpha_r Z_2(l).
\end{aligned}
\end{equation}
For the last equality, the two blocks of \(BQ\) are
\(I\otimes B_1Q_1\otimes I\) and \(DT\otimes B_1\otimes B_2Q_2\).

Suppose both children satisfy
\(\av U^p\le u\) and \(\av Z^p\le1+u\). Since
\((x+y)^p\le x^p+y^p\) for \(x,y\ge0\) and \(0<p\le1\), the same inequalities hold for the parent with
\begin{equation}\label{eq:update}
 u'=u+\beta(p)^t(1+u).
\end{equation}
Indeed the averages involving \(\alpha_r^p Z_2(l)^p\) factor over distinct coordinates. Averaging the first two lines of \eqref{eq:lists} over their two row groups uses their actual sizes, and each group separately satisfies the bound \(u'\).

\subsection{Allocating the tensor factors}

The largest number of nodes is near the leaves. We therefore use the most tensor factors near the root. Define \(S(0)=0\) and \(S(h+1)=h+1+2S(h)\).

\begin{lemma}\label{lem:tree}
Fix \(0<p\le1\), \(0\le q\le1\) and nonnegative integers \(a,b\) such that
\(\beta(p)^a\le q/2\) and \(\beta(p)^b\le1/2\). For integers \(h\ge0\) and \(1\le m\le2^h\) there is a node with \(mw\) rows and width
\[
 1\le w\le2^{a(m-1)+bS(h)}
\]
satisfying
\(\av U^p\le u_h\) and \(\av Z^p\le1+u_h\), where
\(u_h=q(1-2^{-h})\).
\end{lemma}
\begin{proof}
Use a leaf if \(m=1\). Otherwise \(h\ge1\), and the two integers
\(\floor{m/2}\) and \(\ceil{m/2}\) are positive and at most \(2^{h-1}\). Build their nodes by induction at height \(h-1\). Join them using \(t=a+bh\). The ratios of rows to width add to \(m\). Multiplying the two widths by one another and by \(2^{a+bh}\) gives the claimed bound by the recurrence for \(S\). Since \(u_{h-1}\le1\), the extra term in \eqref{eq:update} is at most
\(2(q/2)2^{-h}=u_h-u_{h-1}\).
\end{proof}

\begin{lemma}\label{lem:extract}
Suppose a normalized product with \(N\) rows, width \(w\) and unit diagonal satisfies
\(\av U^p\le\delta\varepsilon^p\) for \(p,\varepsilon>0\), \(0<\delta<1\).
Then \(W(n,\varepsilon)\le\min(n,w)\) for \(1\le n\le(1-\delta)N\).
\end{lemma}
\begin{proof}
At most \(\delta N\) rows have \(U_i>\varepsilon\) by Markov's inequality. Keep any \(n\) of the remaining indices in order, restricting the rows of \(P\) and the matching columns of \(Q\). The diagonal survives, normalization is unchanged, and each retained upper sum can only decrease. The identity gives the other bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:width}]
Take \(q=\delta\varepsilon^p\) and the smallest \(h\ge0\) with \(m\le2^h\). The recurrence gives
\(S(h)=2^{h+1}-h-2\le4m\). Lemma~\ref{lem:tree} gives \(mw\) rows with \(w\le2^{m(a+4b)}\). Form the direct sum of
\[
 r=\ceil{\frac{n}{(1-\delta)mw}}
\]
copies of both factors. The average of \(U^p\) is unchanged, and \((1-\delta)rmw\ge n\). Apply Lemma~\ref{lem:extract} and use \(rw\le n/((1-\delta)m)+w\).
\end{proof}

\section{Choosing the parameters}\label{sec:constants}

\begin{proposition}\label{prop:uniform}
For every \(n\ge2\) and \(0<\varepsilon\le1\),
\[
 W(n,\varepsilon)\le
 \min\left\{n,\frac{(84\log(1/\varepsilon)+1200)n}{\log n}\right\}.
\]
\end{proposition}
\begin{proof}
Take \(p=\delta=1/2\). Since
\(\sqrt{1/2}\le0.708\) and \(\sqrt{3/2}\le1.225\), we have
\(\beta(1/2)\le0.967\), and \(0.967^{21}<1/2\).
For \(L=\log(1/\varepsilon)\) choose
\[
 u=\ceil{\frac{L}{2\log 2}},\qquad
 a=21(u+2),\qquad b=21,\qquad K=(a+4b)\log 2.
\]
Then \(\beta(1/2)^a\le2^{-u}/4\le\sqrt\varepsilon/4\), as needed in Theorem~\ref{thm:width}. Moreover, \(8K+2\le84L+1200\) by \(u\le L/(2\log2)+1\) and \(\log2<1\).

Let \(m=\floor{\log n/(2K)}\). If \(m=0\), the identity suffices since \(\log n<2K\). Otherwise, \(\log n\le4mK\) and \(e^{mK}\le\sqrt n\). Theorem~\ref{thm:width} gives
\[
 W(n,\varepsilon)\log n
 \le (2n/m+\sqrt n)\log n\le(8K+2)n,
\]
where \(\log n=2\log\sqrt n\le2\sqrt n\).
\end{proof}

\paragraph{Strict error budgets.}\label{par:strict}
To obtain \(U_i<\varepsilon\), apply the proof at \(\varepsilon/2\).
Retaining \(8K+2\le84L+1176\log 2+2\) before rounding the constants gives width at most
\[
 \frac{(84\log(1/\varepsilon)+1260\log 2+2)n}{\log n}
 \le\frac{(168\log_2(1/\varepsilon)+1680)n}{\log_2 n}.
\]

\begin{proof}[Completion of Theorem~\ref{thm:scale}]
Proposition~\ref{prop:uniform} gives \(W(n,\varepsilon)\log n\le1200n\gamma\). Add \(W(n,\varepsilon)\gamma\le n\gamma\) and divide by \(\gamma+\log n\). The lower bound was proved in Section~\ref{sec:lower}.
\end{proof}

\paragraph{Constants at slowly decreasing tolerance.}\label{par:constants}
The finite bounds are more informative than the uniform constants when
\(L=\log(1/\varepsilon)\to\infty\) with \(L=o(\log n)\). In this regime they imply
\[
 (2-o(1))\frac{nL}{\log n}
 \ \le\ R(n,\varepsilon)\ \le\ W(n,\varepsilon)\
 \le\left(\frac{\log 2}{\log 2-\tfrac12\log3}+o(1)\right)
       \frac{nL}{\log n}.
\]
For the lower bound the numerator logarithm in Proposition~\ref{prop:lower} is \(L+O(1)\) and the denominator is \((1/2+o(1))\log n\). For the upper bound let \(p=L^{-1/2}\), \(\delta=\exp(-L^{1/4})\), and \(\lambda=-\log\beta(p)\). Differentiating at zero gives
\(\lambda\sim p(\log 2-\tfrac12\log3)\). Choose
\[
 a=\ceil{\frac{pL+\log(2/\delta)}{\lambda}},\qquad
 b=\ceil{\frac{\log2}{\lambda}},\qquad
 m=\floor{\frac{\log n-2\log\log n}{(a+4b)\log2}}.
\]
The first two choices meet the hypotheses of Theorem~\ref{thm:width}.
Now \((a+4b)\log2\sim L\log2/(\log2-\tfrac12\log3)\), so \(m\to\infty\). The additive term is at most \(n/(\log n)^2\), and substituting \(m\) into the other term gives the claimed bound. This leaves a gap between \(2\) and approximately \(4.819\).

\section{Larger row budgets}\label{sec:large}

A large budget can be reduced to budget one by coloring indices. For the reverse direction, consecutive repetitions allow a bounded-budget construction to handle a larger matrix.

\begin{lemma}\label{lem:color}
Let \(k,m\) be positive integers with \(k(m-1)<n\). If \(U_i(A)\le k\) for all \(i\), then \(A\) has a principal submatrix on \(m\) indices, in their original order, with all upper sums at most one.
\end{lemma}
\begin{proof}
This is the reverse greedy coloring used for acyclic digraphs in majority coloring \cite{kreutzer,anastos}, with weights and \(k\) colors. Process the indices from \(n\) down to \(1\). When coloring \(i\), sum \(|A_{ij}|\) over the later indices \(j\) of each color. These \(k\) sums total at most \(k\), so one is at most one. Give that color to \(i\). Subsequent steps color smaller indices and cannot change this sum. Some color class has at least \(m\) indices. Keep any \(m\) of them.
\end{proof}

\begin{lemma}\label{lem:large-lower}
Under the hypotheses of Lemma~\ref{lem:color}, if also \(A_{ii}=1\) and
\(|A_{ij}|\le1\) for \(j<i\), then \(\rank A\ge m/(16(1+\log m))\).
\end{lemma}
\begin{proof}
Apply the lower bound in Theorem~\ref{thm:scale} at budget one to the principal submatrix from Lemma~\ref{lem:color}. If \(m=1\), the unit diagonal suffices. Restriction cannot increase rank.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
The choice \(k=\ceil C\), \(m=\ceil{n/k}\) satisfies \(k(m-1)<n\le km\), so the preceding lemma gives the lower bound without an entry cap above the diagonal.

For the upper bound put \(t=\ceil{k/3}\). Then
\(k\le3t\) and \(2t-1\le C\). The latter holds for \(k=1\) since \(C\ge1\), and for \(k\ge2\) since \(2\ceil{k/3}\le k\) (check the three residues modulo three) and \(k-1<C\).
Start with the normalized factorization for \(3m\) rows at budget one in Theorem~\ref{thm:scale}. Repeat each row of \(P\) and its matching column of \(Q\) consecutively \(t\) times. The new upper sum is at most \(t+(t-1)\), accounting for later groups and later copies of the diagonal. Width is unchanged and \(3mt\ge n\), so keep the first \(n\) indices. The width is at most
\(1201\cdot3m/(1+\log(3m))\le3603m/(1+\log m)\).
Use the identity if it is narrower.
\end{proof}

\section{Ordered measurements and sequential prediction}\label{sec:readout}

\subsection{Separating bounded signals}

\begin{proposition}\label{prop:first}
Let \(P,Q\) satisfy \eqref{eq:norm} with \(PQ\) satisfying \eqref{eq:problem} at budget \(\varepsilon\). Suppose \(x,y\in\R^n\) agree before \(i\), and \(|x_j-y_j|\le L\) for \(j>i\), where \(L\ge0\). If
\(\|Qx-Qy\|_\infty\le\eta\), then
\[
 |x_i-y_i|\le\eta+\varepsilon L .
\]
\end{proposition}
\begin{proof}
The \(i\)-th row of \(P\) applied to \(Q(x-y)\) has magnitude at most \(\eta\). Its value is \(x_i-y_i+\sum_{j>i}(PQ)_{ij}(x_j-y_j)\). The sum has magnitude at most \(\varepsilon L\).
\end{proof}

\begin{corollary}\label{cor:separate}
Let \(L\ge0\) and \(g>\eta+\varepsilon L\). Any width bound \(W(n,\varepsilon)\le w\) gives a single ternary \(d\times n\) matrix \(Q\), \(d\le\min\{n,w\}\), with the following property. If every coordinate difference between two signals has magnitude at most \(L\) and is either zero or of magnitude at least \(g\), then \(\|Qx-Qy\|_\infty\le\eta\) implies \(x=y\). In particular, for \(n\ge2\) and \(0<\varepsilon\le1\) one may take
\[
 w=\frac{(84\log(1/\varepsilon)+1200)n}{\log n}.
\]
\end{corollary}
\begin{proof}
Use the factorization of least width. If the two signals differed, Proposition~\ref{prop:first} at their first difference would contradict the gap. The explicit count follows from Proposition~\ref{prop:uniform}.
\end{proof}

\paragraph{A finite alphabet.}\label{par:alphabet}
For \(x\in\{0,\ldots,q-1\}^n\), \(q\ge2\), take
\(L=q-1\), \(g=1\) and \(\varepsilon=1/(2L)\). If each measurement has error of magnitude at most \(\sigma<1/4\), two compatible signals have measurement differences at most \(\eta=2\sigma\) and must coincide. The order of \(W\) at this budget is
\(\min\{n,n\log q/\log n\}\) for \(n\ge2\). This order concerns normalized ordered readouts. In particular, the rank lower bound makes no assertion about the fewest measurements required by an arbitrary decoder.

The scale \(n/\log n\) for exact binary detection is classical in coin weighing and detecting matrices \cite{erdos,lindstrom64,lindstrom65,cantor}. Integer measurements already tolerate error strictly below half a unit by rounding. Our additional guarantee is the linear bound in Proposition~\ref{prop:first} even for real tails. In the Fourier construction of Bshouty \cite[Section~2]{bshouty}, extracting a top coefficient of magnitude \(2^{-k}\) and rescaling it to one multiplies the normalized Fourier functional's row norm by \(2^k\). Augmented Hadamard codes also use ternary columns \cite{kulhandjian}. Neither integrality nor unique decoding alone supplies a norm-one functional with a uniform tail bound. For a different noise regime, Li and Wang \cite[Theorem~2.1]{liwang} study partial recovery with growing adversarial perturbations.

\subsection{A sequence of linear predictors}\label{sec:eluder}

In the \(\ell_1\)-eluder dimension of Liu, Chung, Szepesv\'ari and Jin \cite[Definitions~16--18]{liu}, an input sequence at scale \(\tau\) requires, at each step, a function with total absolute value at most \(\tau\) on all earlier inputs and value of magnitude greater than \(\tau\) on the current input. The dimension at \(\tau\) allows any common scale \(\tau'\ge\tau\). This variant of the eluder dimension of Russo and Van Roy \cite{russo} also appears in distributional form in \cite[Section~5.1]{wang}.

Consider the bounded linear class
\[
 \mathcal F_d=\{x\mapsto v^\top x:\|v\|_1\le1\},
 \qquad x\in\{-1,0,1\}^d .
\]
For \(0<\tau<1\), \(W(n,\tau)\le d\) is equivalent to existence of a length-\(n\) sequence at scale \(\tau\) in which every current value can be chosen to equal one. Indeed, pad a width-\(W\) factorization with zeros and present the columns of \(Q\) in reverse order. The matching row of \(P\) gives value one and the sum over earlier columns is precisely \(U_i(PQ)\). Conversely, reverse such a sequence to obtain \(Q\) and use the witnesses as rows of \(P\). Value one on a point in the cube forces the row norm to be one.

For each fixed \(0<\tau<1\) this gives length of order \(d\log d\) as \(d\to\infty\). In fact, writing \(K_\tau=84\log(1/\tau)+1200\), choose \(n=\floor{d\log d/(2K_\tau)}\). For all sufficiently large \(d\), \(n\ge d\), and Proposition~\ref{prop:uniform} gives \(W(n,\tau)\le d\).
The matching \(O_\tau(d\log d)\) upper bound holds even without the unit current value. A witness has past Euclidean norm at most its past absolute sum, and the zero predictor belongs to the class. Thus one can use \cite[Proposition~19]{liu} and the Euclidean linear-class bound of \cite[Appendix~C.2, Proposition~11]{russo} with parameter radius one and input radius \(\sqrt d\). The Euclidean lower bound credited to Gaurav Mahajan in \cite[Proposition~5 and Appendix~C]{li} uses a different scale construction. Here both the absolute sum over the past and the maximal current value hold simultaneously.

\paragraph{Online sensitivity.}
Braverman et al.~\cite[Definition~4.2 and Lemma~4.7]{braverman} define online \(\ell_1\) sensitivity and bound its sum in terms of the matrix dimensions and a condition number. Present the columns of \(Q\) in reverse order as rows \(x_1^\top,\ldots,x_n^\top\). For \(i=n+1-t\), taking \(v^\top\) equal to row \(i\) of \(P\) gives
\[
 \max_{v:\,\sum_{s\le t}|x_s^\top v|>0}
 \frac{|x_t^\top v|}{\sum_{s\le t}|x_s^\top v|}
 \ \ge\ \frac{1}{1+U_i(PQ)}\ \ge\ \frac{1}{1+\tau}.
\]
This ratio is invariant under nonzero rescaling of \(v\), so a high sensitivity alone need not supply a witness in \(\mathcal F_d\) with current value one and small past error. For the rows \((1,1)\) and \((1,0)\), the second sensitivity is one by taking \(v=(1,-1)^\top\). Yet the only vector of \(\ell_1\) norm one giving response one on the second row is \((1,0)^\top\), whose first response exceeds every \(\tau<1\).

\section*{Verification and provenance}

\small
The finite inequalities in Theorems~\ref{thm:scale}, \ref{thm:large} and \ref{thm:width}, their determinant and construction lemmas, Proposition~\ref{prop:first} and Corollary~\ref{cor:separate} were formalized in Lean~4. The upper bounds include normalized factorizations. The proofs use Mathlib \cite{mathlib} and a Gram determinant inequality based on Swaminathan~\cite{axiom}. The example, real-spectrum observation, alternative determinant-ratio argument, conversion to strict bounds, asymptotic calculations, alphabet specialization and interpretations via eluder dimension and online sensitivity are proved only on paper.

Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted with proofs, Lean~4 formalization, computations, literature checks, and exposition under the author's direction.

\end{document}